\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={On questions of Almasi and Simonyi about alternating odd cycles in Kneser-like graphs},
  pdfauthor={Tejasvi Singh Tomar}
}

\newcommand{\KG}{\mathrm{KG}}
\newcommand{\SG}{\mathrm{SG}}
\newcommand{\og}{\mathrm{og}}
\newcommand{\Z}{\mathbb{Z}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Alternating odd cycles in Kneser-like graphs]{On questions of Alm\'asi and Simonyi about alternating odd cycles in Kneser-like graphs}
\author{Tejasvi Singh Tomar}
\date{December 2026}

\begin{document}

\begin{abstract}
An oriented odd cycle is alternating if exactly one of its vertices has both positive in-degree and positive out-degree on the cycle. Alm\'asi and Simonyi asked several questions about orientations of Kneser, Schrijver and generalized Mycielski graphs that avoid alternating odd cycles, or that make all shortest odd cycles alternating. We show, with machine-checked certificates, that $\KG(8,3)$ and $\KG(10,4)$ admit no orientation avoiding alternating odd cycles, and that the set of $k$ for which $\KG(2k+2,k)$ admits one is upward closed; hence it is empty or of the form $\{k\ge k_0\}$ with $k_0\ge 5$. We show that $\KG(8,3)$ has no orientation in which all shortest odd cycles are alternating, which answers their second question negatively, and we obtain infinitely many further counterexamples. For Schrijver graphs we prove that $\SG(2k+q,k)$ with $k\equiv -1\pmod q$ always has such an orientation, complementing their result for $k\equiv 0\pmod q$. In the other direction we reduce the remaining cases to a two-parameter family of base cases, certify five of them, and deduce infinite families of Schrijver graphs without such orientations. We conjecture that, when the odd girth is at least $5$, $\SG(2k+q,k)$ has such an orientation if and only if $k\equiv 0$ or $-1\pmod q$.
\end{abstract}

\maketitle

\section{Introduction}

All graphs are finite and simple, and $\og(G)$ denotes the odd girth of $G$. An orientation of an odd cycle $C$ is \emph{alternating} if exactly one vertex of $C$ has one incoming and one outgoing edge of $C$; every other vertex of $C$ is then a source or a sink of $C$. We identify $[n]$ with $\Z_n=\{0,1,\dots,n-1\}$, using the integer order when we speak of the largest element. The Kneser graph $\KG(n,k)$ has the $k$-subsets of $\Z_n$ as vertices, two of them adjacent when disjoint; the Schrijver graph $\SG(n,k)$ is its induced subgraph on the $k$-subsets containing no two cyclically consecutive elements. Both are $(n-2k+2)$-chromatic~\cite{Kneser,Lovasz,Schrijver}. The symmetric shift graph $S_m$ has vertex set $\{(a,b):a,b\in[m],\,a\ne b\}$, with $(a,b)$ adjacent to $(c,e)$ when $b=c$ or $a=e$. For a graph $G$ and $r\ge1$, the generalized Mycielskian $M_r(G)$ has vertices $(v,i)$ with $v\in V(G)$, $0\le i\le r-1$, and an extra vertex $z$; $(u,i)(v,j)$ is an edge when $uv\in E(G)$ and either $|i-j|=1$ or $i=j=0$, and $z$ is adjacent to every $(v,r-1)$~\cite[Definition~6]{AS}.

The directed local chromatic number of an oriented graph is the minimum, over proper colourings, of the largest number of colours on a closed out-neighbourhood. Simonyi and Tardos~\cite[Proposition~14]{ST} showed that it is at most $2$ if and only if the oriented graph contains no alternating odd cycle, and Alm\'asi and Simonyi~\cite[Proposition~3]{AS} observed that $G$ has an orientation without alternating odd cycles if and only if $G\to S_m$ for some $m$; equivalently, if and only if $G$ has an orientation and a proper colouring, with any number of colours, in which every out-neighbourhood is monochromatic. They proved that $\KG(6,2)\not\to S_m$ for all $m$ \cite[Corollary~10]{AS} and that $\KG(2k+2,k)\not\to S_4$ for all $k$ \cite[Theorem~7]{AS}, and asked the following questions~\cite[Section~5]{AS}.

\begin{enumerate}[label=(Q\arabic*),leftmargin=3em]
\item Is there an $m$ with $\KG(8,3)\to S_m$? For which $k\ge3$ is there an $m$ with $\KG(2k+2,k)\to S_m$?
\item Does every Kneser graph $\KG(n,k)$ have an orientation in which every shortest odd cycle is alternating?
\item Which $t$-chromatic Schrijver graphs with $t\ge5$ have such an orientation?
\item Does $M_r(C_{2k+1})$ have such an orientation?
\end{enumerate}

We call a graph \emph{good} if it has an orientation in which every shortest odd cycle is alternating. Alm\'asi and Simonyi proved that $\KG(m(2k+1),mk)$ is good for all $m,k$ \cite[Theorem~19]{AS}, that all $t$-chromatic Schrijver graphs with $t\le4$ are good \cite[Theorem~20]{AS}, and that $M_2(C_5)$ is good \cite[Corollary~18]{AS}.

\begin{theorem}\label{thm:Q1}
For $k\le 4$, $\KG(2k+2,k)\not\to S_m$ for every $m$. The set $\{k:\exists m,\ \KG(2k+2,k)\to S_m\}$ is upward closed. In particular, in~(Q1) the answer is ``no'' for $k=3,4$, and the set of $k$ with a positive answer is either empty or equal to $\{k\ge k_0\}$ for some $k_0\ge5$.
\end{theorem}

The case $k=2$ is \cite[Corollary~10]{AS}; the new cases are $k=3,4$.

\begin{theorem}\label{thm:Q2}
$\KG(8,3)$ is not good. Moreover, for all integers $t\ge1$ and $t\le j\le 2t-1$, the Kneser graph $\KG(10t-2j,\,4t-j)$ is not good. In particular, the answer to~(Q2) is negative.
\end{theorem}

Write $q=n-2k$ and $s=\lceil k/q\rceil$. Then $\og(\KG(n,k))=\og(\SG(n,k))=2s+1$; this is due to Poljak and Tuza~\cite{PT} for Kneser graphs and is stated for Schrijver graphs in \cite[Section~3.2]{AS} (we include a proof in Lemma~\ref{lem:og}). The shortest odd cycles have length at least $5$ exactly when $k>q$; when $k\le q$ every graph in question is good, since an acyclic orientation makes every triangle alternating. Put $d=qs-k\in\{0,\dots,q-1\}$.

\begin{theorem}\label{thm:A}
If $q\ge2$ and $k\equiv-1\pmod q$, then $\SG(2k+q,k)$ is good.
\end{theorem}

The proof adapts the counting argument of \cite[Theorem~19]{AS}. For $q=2$ it recovers the case of odd $k$ in \cite[Theorem~20]{AS}; together with \cite[Theorem~19]{AS} (the case $d=0$) it shows that every Schrijver graph with $d\in\{0,1\}$ is good. For the converse, let $B(q,s)=\SG(2sq+q-4,\,sq-2)$, the Schrijver graph with parameters $q\ge3$, $s\ge2$ and $d=2$.

\begin{theorem}\label{thm:reduction}
Let $q\ge3$ and $s\ge2$. If $B(q,s)$ is not good, then $\SG(2k+q,k)$ is not good for every $k=sq-d$ with $2\le d\le q-1$. The graphs $B(3,2)=\SG(11,4)$, $B(3,3)=\SG(17,7)$, $B(3,4)=\SG(23,10)$, $B(4,2)=\SG(16,6)$ and $B(5,2)=\SG(21,8)$ are not good.
\end{theorem}

\begin{corollary}\label{cor:families}
For every $t\ge1$, the following Schrijver graphs, and the Kneser graphs with the same parameters, are not good: $\SG(5q-2d,\,2q-d)$ for $q\in\{3t,4t,5t\}$ and $2t\le d\le q-1$; and $\SG(7q-2d,\,3q-d)$ and $\SG(9q-2d,\,4q-d)$ for $q=3t$ and $2t\le d\le q-1$. In particular, for every $t'\ge5$ with $t'-2$ divisible by $3$, $4$ or $5$ there are $t'$-chromatic Schrijver graphs of odd girth at least $5$ that are not good.
\end{corollary}

\begin{conjecture}\label{conj}
Let $k>n-2k$. Then $\SG(n,k)$ is good if and only if $k\equiv0$ or $k\equiv-1\pmod{n-2k}$. Equivalently, $B(q,s)$ is not good for all $q\ge3$ and $s\ge2$.
\end{conjecture}

The equivalence of the two formulations follows from \cite[Theorem~19]{AS} and Theorems~\ref{thm:A} and~\ref{thm:reduction}. For~(Q4) we only report evidence: $M_r(C_m)$ is good for
\[
(r,m)\in\{(2,5),(2,7),(3,5),(3,7),(4,7),(2,9),(3,9),(4,9),(5,9)\},
\]
the case $(2,5)$ being \cite[Corollary~18]{AS}.

\begin{remark}
$\KG(8,3)$ is the smallest Kneser graph of odd girth at least $5$ that is not covered by \cite[Theorem~19]{AS}. It has $d=1$, while its Schrijver subgraph $\SG(8,3)$ is good; so Theorem~\ref{thm:A} does not extend to Kneser graphs, and the stability of the pair $\{j,j+1\}$ in its proof is essential. The natural Kneser analogue of Conjecture~\ref{conj} (for $k>n-2k$, $\KG(n,k)$ is good if and only if $(n-2k)\mid k$) is open for every other case with $d=1$, for example $\KG(12,5)$, $\KG(13,5)$ and $\KG(18,7)$.
\end{remark}

The negative statements for specific graphs are proved by computer, with proofs of unsatisfiability in the DRAT format checked by an independent proof checker, and the positive data for (Q4) by checking the computed orientations directly; all deductions from these, and Theorem~\ref{thm:A}, are proved by hand. Section~\ref{sec:computation} describes the computations.

\section{Preliminaries}

\begin{lemma}\label{lem:og}
Let $n\ge 2k$, $q=n-2k\ge1$ and $s=\lceil k/q\rceil$. Then $\og(\KG(n,k))=\og(\SG(n,k))=2s+1$. Moreover, in every $(2s+1)$-cycle $C=(A_0,\dots,A_{2s})$ of $\KG(n,k)$, each element of $\Z_n$ lies in at most $s$ of the sets $A_i$, and the total deficiency $\sum_{x\in\Z_n}(s-|\{i:x\in A_i\}|)$ equals $d=qs-k$.
\end{lemma}

\begin{proof}
Let $C$ be a cycle of length $2s'+1$ in $\KG(n,k)$. Sets containing a common element pairwise intersect, so they are pairwise non-adjacent and form an independent set of the cycle $C$, which has size at most $s'$. Counting incidences, $(2s'+1)k\le ns'=(2k+q)s'$, so $s'\ge k/q$ and $s'\ge s$; for $s'=s$ the deficiency is $ns-(2s+1)k=qs-k$. For the upper bound, the residue map $\Z_{(2s+1)q}\to\Z_{2s+1}$ maps cyclically consecutive elements to cyclically consecutive elements, so taking preimages embeds $\SG(2s+1,s)\cong C_{2s+1}$ into $\SG((2s+1)q,sq)$. Deleting the largest element of each set is a homomorphism $\SG(N,K)\to\SG(N-2,K-1)$~\cite[proof of Theorem~7]{AS}; applying it $sq-k$ times gives a closed walk of length $2s+1$ in $\SG(2k+q,k)\subseteq\KG(2k+q,k)$, which contains an odd cycle of length at most $2s+1$.
\end{proof}

\begin{lemma}[Pull-back]\label{lem:pullback}
Let $\varphi\colon H\to G$ be a homomorphism with $\og(H)=\og(G)=g$. If $G$ is good, then $H$ is good.
\end{lemma}

\begin{proof}
Orient each edge $uv$ of $H$ as $\varphi(u)\varphi(v)$ is oriented in a good orientation of $G$. Let $C$ be a $g$-cycle of $H$. Its image is a closed walk of length $g$ in $G$. If this walk visited a vertex twice, it would split into two closed walks of positive lengths summing to $g$, one of them odd and of length less than $g$, and hence containing an odd cycle shorter than $\og(G)$. So $\varphi$ maps $C$ bijectively onto a $g$-cycle of $G$, preserving the cyclic order and the orientation of every edge. Since that cycle is alternating, so is $C$.
\end{proof}

We use the following homomorphisms; in (i) we assume $k\ge2$.
\begin{enumerate}[label=(\roman*),leftmargin=2.5em]
\item $\delta\colon\SG(n,k)\to\SG(n-2,k-1)$, deleting the largest element~\cite[proof of Theorem~7]{AS}. On Kneser graphs plain deletion is not a homomorphism (it sends $\{1,6,7\}$ in $\KG(8,3)$ outside $\Z_6$); instead we use Stahl's homomorphism $\KG(n,k)\to\KG(n-2,k-1)$~\cite{Stahl}, \cite[Proposition~6.26]{HN}: a set containing exactly one of $n-2,n-1$ loses that element; a set containing neither loses its largest element; a set containing both loses both and gains the largest element of $\Z_{n-2}$ not in it. Both maps keep $q$ fixed; they preserve the odd girth if and only if $k\not\equiv1\pmod q$, and then they raise $d$ by exactly one.
\item $\mu_t\colon A\mapsto\{x\in\Z_{tn}: x\bmod n\in A\}$, a homomorphism $\SG(n,k)\to\SG(tn,tk)$ and $\KG(n,k)\to\KG(tn,tk)$. It replaces $q$ by $tq$, keeps $s$, and replaces $d$ by $td$; in particular it preserves the odd girth.
\item The inclusion $\SG(n,k)\subseteq\KG(n,k)$, which preserves the odd girth by Lemma~\ref{lem:og}.
\end{enumerate}

\section{Proofs}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Write $k=sq-1$ with $s\ge1$, and $n=2k+q$. By Lemma~\ref{lem:og}, $\og(\SG(n,k))=2s+1$ (for $s=1$ this is $3$ and the claim is trivial, but the argument below also covers it), and on every shortest odd cycle the total deficiency is $d=1$: exactly one element lies in $s-1$ of its vertices and every other element lies in exactly $s$ of them. Fix two cyclically consecutive elements $j$ and $j'=j+1$. No vertex of $\SG(n,k)$ contains both. Orient every edge at a vertex containing $j$ away from that vertex, every edge at a vertex containing $j'$ towards that vertex, and all other edges arbitrarily. This is well defined: no edge joins two sets containing $j$ (or two containing $j'$), and an edge between a set containing $j$ and a set containing $j'$ receives the same direction from both rules.

Let $C$ be a shortest odd cycle. At least one of $j,j'$ lies in exactly $s$ vertices of $C$; say $j$ does (the case of $j'$ is symmetric, with all arcs reversed). These $s$ vertices are sources of $C$ and form an independent set of size $s$ in $C\cong C_{2s+1}$. Hence the remaining $s+1$ vertices consist of $s-1$ isolated vertices, each between two sources and therefore a sink of $C$, and one pair $u,v$ of adjacent vertices, each adjacent on $C$ to one source. If $uv$ is oriented from $u$ to $v$, then $u$ is the only vertex of $C$ with an incoming and an outgoing edge of $C$. So $C$ is alternating.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
Fix $q\ge3$, $s\ge2$, and for $2\le d\le q-1$ let $G_d=\SG(2(sq-d)+q,\,sq-d)$, so $G_2=B(q,s)$. For $d\le q-2$ we have $sq-d\not\equiv1\pmod q$, so $\delta\colon G_d\to G_{d+1}$ preserves the odd girth. If $G_{d+1}$ were good, then $G_d$ would be good by Lemma~\ref{lem:pullback}. Inductively, if $G_2$ is not good, no $G_d$ is good. The five base cases are certified by computer (Section~\ref{sec:computation}).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:families}]
Apply $\mu_t$ to the base cases: from $B(q_0,s)$, which has $d=2$, Lemma~\ref{lem:pullback} gives a non-good graph with parameters $(tq_0,s,2t)$; applying $\delta$ for fixed $q$ and $s$ as in the proof of Theorem~\ref{thm:reduction} gives all $2t\le d\le tq_0-1$. The base cases $B(3,2)$, $B(4,2)$, $B(5,2)$ give $s=2$ and $q\in\{3t,4t,5t\}$; $B(3,3)$ and $B(3,4)$ give $s=3,4$ and $q=3t$. The Kneser graphs with the same parameters contain these Schrijver graphs with the same odd girth, so they are not good by Lemma~\ref{lem:pullback} applied to the inclusion. The chromatic number of $\SG(n,k)$ is $q+2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Q2}]
$\KG(8,3)$ is not good by a certified computation (Section~\ref{sec:computation}). It has $q=2$, $s=2$, $d=1$. Applying $\mu_t$ gives $\KG(8t,3t)$ with $q=2t$, $s=2$, $d=t$, and applying Stahl's homomorphism $j-t$ times, keeping $q$ and $s$ fixed, gives $\KG(10t-2j,4t-j)$ with $d=j$, for $t\le j\le 2t-1$; each step preserves the odd girth, so by Lemma~\ref{lem:pullback} none of these graphs is good. Corollary~\ref{cor:families} gives further non-good Kneser graphs, with $q$ odd, such as $\KG(11,4)$, $\KG(17,7)$, $\KG(21,8)$ and $\KG(23,10)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Q1}]
For $k\ge2$, composing Stahl's homomorphism $\KG(2k+2,k)\to\KG(2k,k-1)$ with a homomorphism $\KG(2k,k-1)\to S_m$ shows that the set in question is upward closed. Since $\KG(10,4)\not\to S_m$ for every $m$ (certified, Section~\ref{sec:computation}), the claim holds for $2\le k\le4$. For $k=1$, $\KG(4,1)=K_4$, and every orientation of $K_4$ has a vertex with two out-neighbours, which are adjacent and cannot share a colour.
\end{proof}

\section{Computations}\label{sec:computation}

We used the SAT solver CaDiCaL~3.0.1~\cite{CaDiCaL2,CaDiCaL}, which emitted proofs of unsatisfiability in the DRAT format, checked with \texttt{drat-trim}~\cite{dratTrim}. The CNF generators are short Python scripts; they are the part of the pipeline that is not formally verified. For every unsatisfiability certificate in Table~\ref{tab:cert}, an independently written encoder (different code, different variable numbering) produced a formula expressing the same statement (for $\KG(10,4)$ in part~(a): the same statement for an induced, vertex-minimal $89$-vertex subgraph, which suffices), and this formula was again solved and its DRAT proof checked. The satisfiable instances in part~(b) were checked by testing the computed orientation directly against an independently computed list of shortest odd cycles; the control $\SG(8,3)$ below was checked by testing the computed colouring and orientation directly.

\subsection*{Homomorphisms to shift graphs} For a graph $G$, we use a variable $o_{uv}$ for the orientation of each edge and a variable $e_{uv}$ for each non-adjacent pair $u,v$ (``same colour''), with clauses $e_{uv}\wedge e_{vw}\to e_{uw}$ (or $\to\bot$ if $u\sim w$) and, for every vertex $u$ and neighbours $a,b$ of $u$, $(u\to a)\wedge(u\to b)\to e_{ab}$ (or $\to\bot$ if $a\sim b$). Satisfying assignments correspond to orientations together with proper colourings (colour classes being the classes of $e$) with monochromatic out-neighbourhoods, so this encodes ``$G\to S_m$ for some $m$'' without bounding $m$. On $\KG(6,2)$ it is unsatisfiable and on $\SG(8,3)$ satisfiable, in agreement with \cite{AS}. For $\KG(8,3)$ we also ran a third, structurally different encoding, with explicit colour variables for $|V|=56$ colours (enough for any colouring) and the symmetry breaking ``vertex $i$ receives a colour of index at most $i$''; it is unsatisfiable as well, but we did not record a DRAT proof for this run, so it serves only as a cross-check. By greedy vertex deletion we found an induced subgraph of $\KG(10,4)$ on $89$ vertices that already admits no homomorphism to any $S_m$ and is vertex-minimal with this property.

\subsection*{Good orientations} For a graph $G$ with odd girth $g$ we list $g$-cycles, use a variable per edge for its orientation and an auxiliary variable per path $u v w$ expressing that $v$ has one incoming and one outgoing edge on it, and require, for every listed cycle, that at most one of its $g$ auxiliary variables is true (at least one is automatic by parity). If the clauses for a subset of the $g$-cycles are unsatisfiable, then $G$ is not good. For $B(5,2)$ and $B(3,4)$ we used only the cycles through $3$ of the $57$ (respectively $2$ of the $14$) orbit representatives of $D_n$ on the vertices, closed under the dihedral group $D_n$ acting on $\Z_n$; each listed cycle was checked independently to be a cycle of length $g$ in $\SG(n,k)$. The total numbers of $g$-cycles were computed independently as $\operatorname{tr}(A^g)/(2g)$, where $A$ is the adjacency matrix; this is valid because $g$ is the odd girth, so every closed walk of length $g$ traverses a $g$-cycle, and each $g$-cycle is counted $2g$ times.

\begin{table}[h]
\centering
\small
\caption{Certified instances. ``UNSAT'' and ``not good'' entries come with DRAT proofs; the time in parentheses (or in the last column of part~(a)) is the \texttt{drat-trim} verification time.}\label{tab:cert}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\multicolumn{6}{@{}l}{(a) $G\to S_m$ for some $m$ (unbounded encoding)} \\
graph & $|V|$ & variables & clauses & result & DRAT check \\
\midrule
$\KG(8,3)$ & 56 & 1{,}540 & 103{,}320 & UNSAT & $<$0.1\,s \\
$\KG(10,4)$ & 210 & 21{,}945 & 7{,}601{,}370 & UNSAT & 13.8\,s \\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\multicolumn{6}{@{}l}{(b) good orientations} \\
graph & $|V|$ & $g$ & $g$-cycles used / total & clauses & result (check) \\
\midrule
$\KG(8,3)$ & 56 & 5 & 5{,}040 / 5{,}040 & 60{,}480 & not good ($<$0.1\,s) \\
$\SG(11,4)=B(3,2)$ & 55 & 5 & 2{,}750 / 2{,}750 & 37{,}620 & not good ($<$0.1\,s) \\
$\SG(14,5)$ & 196 & 5 & 210{,}798 / 210{,}798 & 2{,}359{,}812 & not good (1.1\,s) \\
$\SG(16,6)=B(4,2)$ & 336 & 5 & 94{,}488 / 94{,}488 & 1{,}228{,}400 & not good (0.8\,s) \\
$\SG(17,7)=B(3,3)$ & 204 & 7 & 52{,}394 / 52{,}394 & 1{,}164{,}330 & not good (0.5\,s) \\
$\SG(21,8)=B(5,2)$ & 2{,}079 & 5 & 436{,}233 / 3{,}163{,}608 & 6{,}476{,}106 & not good (27.9\,s) \\
$\SG(23,10)=B(3,4)$ & 506 & 9 & 267{,}720 / 612{,}122 & 9{,}794{,}228 & not good (5.2\,s) \\
\midrule
$\SG(13,5)$ & 91 & 5 & 858 / 858 & & good \\
$\SG(19,8)$ & 285 & 7 & 6{,}954 / 6{,}954 & & good \\
$\SG(18,7)$ & 540 & 5 & 20{,}394 / 20{,}394 & & good \\
\bottomrule
\end{tabular}
\end{table}

The good instances in part~(b) have $d=1$ and are also covered by Theorem~\ref{thm:A}. The base case $B(4,3)=\SG(24,10)$ (50 minutes) and the instance $\KG(12,5)$ of~(Q1) were not decided within our time limits; for the latter we tried a $343$-vertex subgraph (the preimage of the $89$-vertex obstruction under Stahl's homomorphism; $2$ hours) and bounded-colour encodings ($25$ minutes). A negative answer for $\KG(12,5)$ would show $k_0\ge6$, and a positive one would give $k_0=5$.

\section*{Data availability}
The encodings, CNF files, DRAT proofs, cycle lists and verification scripts, together with their SHA-256 hashes, are deposited in the companion archive accompanying this note.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\end{document}